\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.37in,textheight=9in,headsep=17pt,centering]{geometry}
\usepackage{booktabs,enumitem,array,tabularx,microtype,tikz,needspace}
\DeclareMicrotypeSet[expansion]{manuscript}{encoding={T1,TS1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{manuscript}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{18364F}
\definecolor{sea}{HTML}{00655F}
\definecolor{steel}{HTML}{405A6C}
\definecolor{brick}{HTML}{9D431B}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\color{ink}\@title\par\end{center}}
\renewcommand{\@captionfont}{\normalfont\small}
\renewcommand{\@captionheadfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.12\baselineskip plus 4pt minus 2pt}{.62\baselineskip}%
  {\normalfont\large\scshape\centering\color{ink}}}
\makeatother
\usepackage[colorlinks,linkcolor=ink,urlcolor=sea,citecolor=sea,bookmarksnumbered,
  pdfdisplaydoctitle,pdftitle={Quantum Boundary Length for Rooted SLE Cuts of a Marked Sphere},
  pdfauthor={Da Wu},pdfsubject={Joint large deviations for the seam, the boundary measures and the fields},
  pdfkeywords={Liouville quantum gravity, quantum disk, large deviations, conformal welding, SLE}]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheoremstyle{result}{9pt plus 2pt minus 2pt}{7pt plus 2pt minus 2pt}
  {\itshape}{}{\color{ink}\bfseries}{.}{.48em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\D}{\mathbb D}\newcommand{\T}{\mathbb T}\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}\newcommand{\Sph}{\widehat{\C}}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\IL}{I^{\mathrm L}}
\newcommand{\s}{\sigma}
\newcommand{\kap}{\kappa}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\newcommand{\contentsrow}[2]{\ref{#1}&\hyperref[#1]{#2}&\pageref{#1}\\}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Prob}{\mathbb P_{\rm sph}}
\newcommand{\Paux}{\mathbb P_0}

\newcommand{\ol}{\overline}
\newcommand{\one}{\mathbf 1}
\title[Quantum Boundary Length for Rooted SLE Cuts]{Quantum Boundary Length for Rooted SLE Cuts\\of a Marked Sphere}
\author{Da Wu}
\date{28 December 2026}
\begin{document}
\begin{abstract}
An independent rooted SLE loop cuts a Liouville sphere with fixed heavy
insertions into two disks. We prove an extension theorem for the
large deviation principle of the loop, fields and areas. It adds both
boundary measures, their common pushforward to the sphere and their
total length without changing the cost. The extension includes contacts
with marked points and a heavy insertion at the root. We use a marked
version of quantum disk welding to obtain local perimeter moments of
order $\zeta/\gamma^2$ for every $0<\zeta<8$. A Gaussian projection
then gives decay in small balls with exponent arbitrarily close to one.
This permits every fixed insertion of order less than two. We state the
companion large deviation principle used as input separately.
\end{abstract}
\maketitle

\begin{center}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{.91\linewidth}{@{}r@{\hspace{1.1em}}l@{\extracolsep{\fill}}r@{}}
\toprule
\multicolumn{2}{@{}l}{\textsc{Contents}}&\textsc{Page}\\ \midrule
\contentsrow{intro}{The Boundary-Length Principle}
\contentsrow{aux}{Two Area Marks and One Length Mark}
\contentsrow{mom}{Perimeter Moments Under Interior Constraints}
\contentsrow{base}{Identifying the Unweighted Boundary Measures}
\contentsrow{pole}{A Gaussian Projection at Each Heavy Mark}
\contentsrow{reg}{Regularization on the Whole Circle}
\contentsrow{apps}{Consequences and Tests of the Exponents}
&\hyperref[refs]{References}&\pageref{refs}\\
\bottomrule
\end{tabular*}
\end{center}

\section{The Boundary-Length Principle}\label{intro}
A circle passing through a prescribed point has finite Loewner energy.
Hence even a mark that almost surely misses a random loop can lie on
a limiting seam at finite cost. Near such a mark of order $\chi$ the
factor in quantum length is comparable to $d^{-\chi/2}$, where $d$
is distance to the mark. Weak convergence of the unweighted length
alone gives no control of the resulting integral.

We prove that the length is determined at large deviation scale by
the same data as the cut fields. Two facts are important. The two
auxiliary quantum disks have a \emph{common} perimeter. Also, the reference
Gaussian field on the sphere is independent of the loop. The first
fact gives twice the moment range afforded by a single free boundary
field in our estimate. The second turns that range into a local
bound at deterministic points, including the root.

For speed $\gamma^{-2}$ the lower and upper bounds concern
$\gamma^2\log\Prob(B)$ for an open or closed set $B$, respectively.
The bound in each case is minus the infimum of the rate over $B$.
A good rate has compact sublevels.

\Needspace{8\baselineskip}
\subsection{The Probability and the Input}
Use the round metric $g(z)|\dd z|^2$ on $\Sph$, where
$g(z)=4/(1+|z|^2)^2$. Write $d$ for its distance. Let $X$ be the
round-mean-zero Gaussian free field (GFF) with covariance
\[
 G(z,w)=\log\frac1{|z-w|}-\tfrac14(\log g(z)+\log g(w))+c_0,
 \qquad c_0=\log 2-\tfrac12.
\]
Use the extension in round coordinates at infinity. Set
$\kap=\gamma^2$, $Q=2/\gamma+\gamma/2$. We always take $\gamma>0$
sufficiently small, in particular $\kap<\min(1,\delta)$ with
$\delta$ defined below. For distinct fixed $p_j\in\Sph$ put
\begin{equation}\label{orders}
 0<\chi_j<2,\quad S=\sum_j\chi_jG(\cdot,p_j),\quad
 \delta=\sum_j\chi_j-4>0,\quad\Lambda>0.
\end{equation}
The marks are fixed before cutting. One may be the root $0$.
With Wick ordering relative to $X$, let
\[
 M_\gamma=e^{\kap c_0/2}e^S{:}e^{\gamma X}{:}\dd A_g,\qquad
 R_\gamma=M_\gamma(\Sph).
\]
Our probability $\Prob$ has density proportional to
\begin{equation}\label{law}
 \exp\{((\delta-\kap)t-\Lambda e^t R_\gamma)/\kap\}
 \dd t\,\PP_X(\dd X)\,P_\kap^{a,b}(\dd\eta).
\end{equation}
Here $P_\kap^{a,b}$ is Zhan's oriented SLE loop measure
$\mathfrak n_\kap$ rooted at zero \cite[Theorem 4.1]{zhan}, restricted
to $a$ in the left component $\Omega_+$ and $b$ in the right component
$\Omega_-$, then normalized. The anchors $a,b$ are distinct and nonzero.
They may be marks. Denote the product $\PP_X\otimes P_\kap^{a,b}$ by $\Paux$.

We specify the variables $Z_\gamma$ from the companion manuscript
\cite{fixed}. Use oriented based Jordan loops with the uniform spherical
distance modulo increasing reparametrization. For a finite list $P\subset\Sph\setminus\{0\}$
containing the anchors and the nonroot marks record discrete labels
$\s(p)$ with $\s(a)=+$, $\s(b)=-$. Allow
$p\in\ol{\Omega_{\s(p)}}$ in the state space. Thus labels survive contact.
Use the charts $F_i:\ol\D\to\ol{\Omega_i}$, $i=+,-$, from \cite[\S6]{fixed}.
They send $1$ to zero and the two other cube roots of unity to the
one-third and two-thirds points of the total drop of
$\int d(x,\eta[0,s])\dd A_g(x)$, interchanging the latter two on the
right. They vary continuously in the uniform metric by Rad\'o's theorem.
Keep both charts and, for each $p\in P$, its closed-disk preimage $w_p$
on the labelled side and the radius $(1-|w_p|^2)|F'_{\s(p)}(w_p)|_g$,
set to zero at contact. Here $|F'|_g=\sqrt{g(F)}|F'|$ in a finite chart.
The remaining coordinates are
\begin{align}
 Y_\gamma&=S+\gamma X+t,\qquad \mu_\gamma=e^tM_\gamma,\nonumber\\
 U_{\gamma,i}&=Y_\gamma\circ F_i+\gamma Q\log|F_i'|_g,\qquad
 m_{\gamma,i}=(F_i^{-1})_*(\mu_\gamma|_{\Omega_i}).\label{fields}
\end{align}
The field norms are $H^{-1}(\Sph)$ and $(H^1(\D))^*$ respectively.
All finite positive measures have the weak topology on the indicated
compact space, including the boundary for a disk. The round mean of
$Y_\gamma$ recovers $t$.

\lead{Input from the companion manuscript.}
We use Theorem 2 of \cite{fixed} as an explicit hypothesis.
The laws of $Z_\gamma$ satisfy a good large deviation principle
(LDP) at speed $1/\kap$. Its finite-rate points $z$ are given by
the labelled geometry above, a round-mean-zero $v\in H^1(\Sph)$ and
$t\in\R$. The ambient pair is $(Y,e^Y\dd A_g)$ with $Y=S+v+t$.
In \eqref{fields} replace $\gamma Q$ by 2, use $Y$ and pull back
the area on each open side. The rate there is
\begin{align}
 I(z)&=\IL(\eta)+D(v)-\delta t+\Lambda e^t R(v)-m_*,
 &D(v)&=\frac{1}{4\pi}\int|\nabla_gv|^2\dd A_g,\label{rate}\\
 R(v)&=\int e^{S+v}\dd A_g,
 &m_*&=\min_{v,t}\{D(v)-\delta t+\Lambda e^tR(v)\}.\nonumber
\end{align}
Here $\IL$ is loop Loewner energy with chordal driving cost
$\frac12\int\dot W^2$ in capacity $2s$. We specify two further estimates
from the same manuscript in Section~\ref{aux}. Our extension does
not require any boundary convergence hypothesis on the fields.

\subsection{Quantum Length}
Write $\T=\partial\D$ with Euclidean arclength $\dd s$. For a scaled
disk field $U$ use quantum boundary length with local regularization
$h^{\kap/4}\exp(U_h/2)\dd s$ in a flat boundary chart, where $U_h$
is the inward semicircle average. The coordinate change adds
$\gamma Q\log|\psi'|$ to the scaled field pulled back by $\psi$.
We give a construction by testing away from the root and assigning it
zero mass. Section~\ref{reg} also proves convergence of whole-circle
regularizations. This fixes the multiplicative convention.

\begin{theorem}[Joint Boundary Measures and Common Length]\label{main}
Under the stated inputs, take the quantum lengths $\nu_{\gamma,i}$
of $U_{\gamma,i}$ on $\T$. For all sufficiently small $\gamma$ they
are finite, diffuse and of full support almost surely, and
\[
 \lambda_\gamma=(F_+)_*\nu_{\gamma,+}=(F_-)_*\nu_{\gamma,-},
 \qquad \ell_\gamma=\lambda_\gamma(\Sph)\in(0,\infty).
\]
The tuple $(Z_\gamma,\lambda_\gamma,\nu_{\gamma,+},\nu_{\gamma,-},\ell_\gamma)$
satisfies a good LDP at speed $\gamma^{-2}$. For $I(z)<\infty$ put
\begin{equation}\label{target}
 u_i=v\circ F_i+2\log|F_i'|_g,\qquad
 \dd\nu_i(x)=
 \exp\!\left(\tfrac12\{\Tr u_i(x)+S(F_i(x))+t\}\right)\dd s(x).
\end{equation}
Use this density off the finitely many preimages of poles and
give them zero mass. Both pushforwards equal a finite measure
$\lambda$, with $\ell=\lambda(\Sph)>0$. The joint rate equals $I(z)$
at these coordinates and $+\infty$ elsewhere. The same conclusion
holds on adjoining $\log\ell_\gamma$.
\end{theorem}

\lead{Proof in outline.}
We first remove $S+t$. Two auxiliary area marks and a length mark
give a comparison with Gaussian disks by the welding identity of
Ang, Holden and Sun \cite{ahs}. We check the density in
Section~\ref{aux}. With two interior averages bounded, we prove
a high moment estimate in Section~\ref{mom}. Compact sets of
Gaussian disk fields and their lengths identify the unweighted
limit in Section~\ref{base}. A projection of the sphere field onto
a function constant on a small ball handles every pole in
Section~\ref{pole}. This last estimate provides the uniformity
missing from weak convergence.

\lead{A consequence.}
The two quantum boundary clocks and their inverses satisfy
a joint LDP at the same speed. Section~\ref{apps} gives their rate
and computes the optimal constant mode under a perimeter penalty.
The proof concerns a rooted loop chosen independently in
\eqref{law}. The length mark is used only in the comparison.

\section{Two Area Marks and One Length Mark}\label{aux}
\subsection{Changes of Probability}
Two inputs from \cite[\S\S4--6]{fixed} will be used for events of
$(X,\eta)$ only. Write $n_\kap(p,q)$ for the mass of the restriction
defining $P_\kap^{p,q}$. For any fixed distinct nonzero $p,q$,
\begin{equation}\label{ratios}
 \lim_{\kap\downarrow0}\kap\log\frac{n_\kap(p,q)}{n_\kap(a,b)}=0,\qquad
 \Prob(B)\le e^{C/\kap}\Paux(B)^{1/2}.
\end{equation}
For the first, the common capacity normalization of
\cite[\S4, proof of Theorem 1]{fixed} gives limiting log mass zero
at speed $1/\kap$ for either restriction, since each admits a
strictly separating generalized circle through the root. In using the
ratio we always retain the intersection of the two restriction events
before dropping one of them. For the second, integrating out $t$
gives density $R_\gamma^{-s_\gamma}/\E R_\gamma^{-s_\gamma}$ relative
to $\Paux$, where $s_\gamma=\delta/\kap-1$. Apply Cauchy--Schwarz,
$\E R_\gamma^{-2s_\gamma}\le 1+\E R_\gamma^{-2\delta/\kap}
\le e^{C/\kap}$ by the small-mass lemma of \cite[\S5]{fixed},
and Jensen's inequality with $\sup_\gamma\E R_\gamma<\infty$.
No bound on this density pointwise in $X$ is used.

\subsection{A Comparison of Infinite Measures}
Fix finite auxiliary points $p,q$ distinct from each other, the root
and the prescribed marks. On the event $p\in\Omega_+$, $q\in\Omega_-$
take the conformal maps $f_i$ of the disk onto these components with
$f_+(0)=p$, $f_-(0)=q$, $f_i(1)=0$. Put
\begin{align}
 A_\kap&=\kap\{G(\cdot,p)+G(\cdot,q)+\tfrac12 G(\cdot,0)\},
 & b_\kap&=4-\tfrac32\kap,\nonumber\\
 W_i&=(\gamma X+A_\kap+\tau)\circ f_i+\gamma Q\log|f_i'|_g,
 & a_\kap&=2-\kap.\label{light}
\end{align}
Here $\tau$ is a new real constant mode. Consider the infinite measure
\begin{equation}\label{infinite}
 \mathcal H_\kap=e^{-b_\kap\tau/\kap}\dd\tau\,\PP_X(\dd X)\,
                  P_\kap^{p,q}(\dd\eta).
\end{equation}

For comparison let $Y_1,Y_2$ be independent free boundary GFFs
on $\D$ pinned to have boundary mean zero, of covariance
\[
 N(z,w)=-\log|z-w|-\log|1-z\bar w|.
\]
In paired formulas identify $1,2$ with $+,-$. Write $\Pi$ for their
joint probability. Use the boundary chaos
$N_{\gamma,i}={:}\exp(\gamma Y_i/2){:}\dd s$ and set
\begin{equation}\label{diskdata}
 \begin{split}
 D_\kap(z)&=\kap N(z,0)+\tfrac{\kap}2N(z,1)
        =-\kap\log|z|-\kap\log|1-z|,\\
 N_i^*(\dd x)&=|1-x|^{-\kap/2}N_{\gamma,i}(\dd x),
 \qquad L_i=N_i^*(\T).
 \end{split}
\end{equation}
Here and below a trace of the GFF in an exponential denotes its
regularized chaos. For this kernel the boundary variance in a
semicircle of radius $h$ is $2\log(1/h)+o(1)$ in a locally flat
coordinate with derivative of modulus one. After scaling, the
two logarithms combine to the potential of the uniform unit circle
on itself, which is zero. This explains the Wick convention above.
Equivalently one can transport the half-plane semicircles. The
coordinate factor is $|\psi'|^{\gamma Q/2-\kap/4}=|\psi'|$.
A different fixed length unit must be used consistently on both
disks and in disintegration over length.

\begin{proposition}[Auxiliary Pair Law]\label{pair}
The joint image of \eqref{infinite} under the two fields $W_i$ and
their intrinsic lengths is the image of
\begin{equation}\label{pairlaw}
 C_\kap(p,q)\,e^{-u/2}
       \exp\{-a_\kap(t_1+t_2)/\kap\}\dd u\,\Pi(\dd Y_1,\dd Y_2),
 \qquad t_i=u-2\log L_i,
\end{equation}
under
\[
 (W_i,\text{length on }\T)=(\gamma Y_i+D_\kap+t_i,e^{t_i/2}N_i^*).
\]
Here $u\in\R$, $\ell=e^{u/2}$ is the common length and
$0<C_\kap(p,q)<\infty$. Under \eqref{infinite} the length measures
pushed forward by the two $f_i$ agree almost everywhere.
\end{proposition}

\begin{proof}
\lead{Marking the welded sphere.}
Use the uniform embedding of the unmarked welding in
\cite[Theorem 1.1, Lemma 3.4]{ahs}. Up to a positive scalar this
is the product of the uninserted sphere Liouville field measure
and the unrooted SLE loop measure. Sample a point $p$ from quantum
area on the left, $q$ from quantum area on the right, and $z$ from
the common seam length, all three \emph{unnormalized}. Coincidences
have zero measure. The resulting embedded density, before fixing
the points and up to a scalar, is
\begin{equation}\label{palm}
 \mathrm{LF}_{\Sph}^{(\gamma,p),(\gamma,q),(\gamma/2,z)}(\dd\phi)
 \one_{\{p\ {\rm left},\,q\ {\rm right}\}}\,
 \mathfrak n_{\kap,z}(\dd\eta)\dd^2p\dd^2q\dd^2z .
\end{equation}
Indeed the seam version of Gaussian insertion uses Minkowski
content with parameter $d_\kap=1+\kap/8$ and field charge $\gamma/2$
by \cite[Lemmas 3.6--3.7 and proof of Lemma 3.5]{ahs}. Its length
unit relative to intrinsic length enters only the scalar here.
The Palm identity of \cite[Theorem 4.2, (4.6)]{zhan} turns the
content-marked unrooted measure into the rooted one times plane
area. Each area marking then inserts $\gamma$ by
\cite[Lemma 2.12]{ahs}. To iterate these identities, restrict to
three disjoint coordinate neighborhoods. On each new neighborhood
the previous insertions add continuous functions, giving precisely
the pairwise factors in the multiple-insertion law by Gaussian
translation. Exhaust the distinct triples. The side indicators
are independent of the field for a fixed loop and fixed points.

The passage to a prescribed triple is justified by uniform embedding.
By \cite[Lemma 2.14]{ahs} the Haar image at three distinct points
has density proportional to $|(p-q)(q-z)(z-p)|^{-2}$. It is independent
of the original marked surface, by right invariance. Thus the
factorization into this density and the measure in the unique
three-point embedding holds for almost every triple. It extends to
each distinct triple by M\"obius covariance
\cite[Proposition 2.11]{ahs}, \cite[Theorem 4.1]{zhan}.
In fact the field powers $2\Delta_\alpha=\alpha(Q-\alpha/2)$
are $2,2,d_\kap$, and the rooted loop contributes $2-d_\kap$
at $z$. Together they give the three plane Jacobians. Equivalently
one can transport a single triple of full validity to the desired
one. We now take $z=0$ and absorb $n_\kap(p,q)$ in the scalar.

\lead{Gauge for the sphere.}
Here is the recentering calculation, including its sign. In the plane
gauge of \cite{ahs} the kernel equals $G(x,y)+A(x)+A(y)$ with
$A(x)=\log|x|_++\tfrac14\log g(x)-c_0/2$ and $|x|_+=\max(1,|x|)$.
Subtract $(Q/2)\log g$ from the planar field to use the round metric.
If $B=5\gamma/2$ is the sum of charges, the excess deterministic
background over $\sum\alpha_jG(\cdot,z_j)$ is $(B-2Q)A$ plus
a constant. Write the old Gaussian as $X+C$ by removing its round
mean $C$. Then $\operatorname{Cov}(X(x),C)=A(x)-\ol A$ with
$\ol A$ the round mean. Absorbing $C$ into the old constant $c$
in $e^{(B-2Q)c}\dd c$ tilts the Gaussian by $e^{(2Q-B)C}$.
Its mean shift cancels the nonconstant excess. Absorb the remaining
deterministic constant and rescale by $\gamma$. This gives
\eqref{light}--\eqref{infinite} since $\gamma(2Q-B)=b_\kap$.

\lead{Counting the length factors.}
On the disk side \cite[\S2.4]{ahs} uses
$\ell\dd\ell\,\mathrm{QD}(\ell)^{\otimes2}$ and uniform relative
phase. The length mark supplies one more $\ell$. Given the disks,
if $V$ is the uniform fraction of this mark on the first disk and
$U$ is the independent uniform phase, $(V,U-V\bmod 1)$ is a pair
of independent uniforms. On each disk the unnormalized area sample
and the \emph{probability} boundary sample give
$\mathrm{QD}_{1,1}(\ell)/\ell$, where both marks in
$\mathrm{QD}_{1,1}$ are unnormalized \cite[Definition 2.10 and (3.2)]{ars}. We therefore obtain
\begin{equation}\label{lengthfactors}
  \ell^2\dd\ell
       \left(\ell^{-1}\mathrm{QD}_{1,1}(\ell)\right)^{\otimes2}
       =\dd\ell\,\mathrm{QD}_{1,1}(\ell)^{\otimes2}.
\end{equation}
A fixed orientation or a labelling choice changes at most the scalar.

\lead{Gauge for each disk.}
By \cite[Lemma 3.8, Proposition 3.9]{ars} each marked disk in
the half-plane with marks $i,0$ has bulk charge $\gamma$ and
boundary charge $\gamma$ (coefficient $\gamma/2$ in the field).
Transport by $T(z)=i(1-z)/(1+z)$. The half-plane kernel pulled
back is $N(z,w)+A_D(z)+A_D(w)$, with
$A_D=2\log|T|_+-\log|T'|$. The excess background including
$Q\log|T'|$ is $(3\gamma/2-Q)A_D$ up to a constant. The same
recentering with boundary mean cancels it. The unique disk
embedding with marks $0,1$ consequently has field
$\gamma Y_i+D_\kap+t_i$ and mode density
$e^{-a_\kap t_i/\kap}\dd t_i$ up to a scalar. The boundary
weight in \eqref{diskdata} follows since $|x|=1$.

Disintegrate each disk against Lebesgue length. Its Jacobian is
$\dd t_i=2\dd\ell/\ell$. Using both densities in
\eqref{lengthfactors} gives $4\ell^{-2}\dd\ell=2e^{-u/2}\dd u$,
as asserted. Versions for almost every $\ell$ suffice in this integral.
The common pushforward follows from the welding itself. Translation
of both fields by $h$ sends $u$ to $u+h$. The density ratio at the
translated argument is $e^{-b_\kap h/\kap}$, since
$2a_\kap+\kap/2=b_\kap$, an independent check on the factors.
\end{proof}

\subsection{Removing the Auxiliary Insertions}
At $\tau=0$ denote the common measure of Proposition~\ref{pair}
on the sphere by $\lambda_\gamma^A$. Although \eqref{infinite} uses
Lebesgue measure in $\tau$, subtracting a constant multiplies length
by the corresponding exponential. Thus disintegration, or integration
over $0\le\tau\le1$ followed by subtraction of $\tau$, defines the
objects almost surely at $\tau=0$. Put
\begin{equation}\label{remove}
 \lambda_\gamma^0=e^{-A_\kap/2}\lambda_\gamma^A,\qquad
 U_{\gamma,i}^0=U_{\gamma,i}-t-S\circ F_i.
\end{equation}
The multiplier is uniformly bounded above and continuous with value
zero at its poles. Away from zero the pushed-forward local lengths
of $U_{\gamma,i}^0$ equal $\lambda_\gamma^0$. Indeed the other two
poles are strictly inside their sides, and the change of disk chart
is an automorphism. The identity follows by continuous shifts of the
regularization and boundary coordinate covariance. For clarity, the
local $L^2$ argument for the latter is given in Section~\ref{reg}.
The Gaussian disk lengths are diffuse with full support. These
properties also follow from the local second moment estimate there
and the Gaussian zero-one law for vanishing on an open interval
(invariant under all smooth translations). Hence the measures agree
on the whole seam by assigning zero to the root.

Choose $p,q$ from a countable dense set disjoint from the prescribed
points. The events of opposite specified sides cover all our loops.
On overlaps the construction agrees by the local formula and
diffuseness. This gives measurable versions under $\Paux$ and under
\eqref{law}, using \eqref{ratios}. More explicitly, all local limits
can be taken against countably many continuous tests in compact
subarcs, using convergence in probability and measurable versions.
A fixed nonroot point almost surely misses the SLE trace
\cite[\S4]{fixed}. Thus the remaining prescribed marks cause no
ambiguity in the local definition. For a deterministic smooth
translation $\gamma X\mapsto\gamma X+h$, length changes by
$e^{h/2}$ on the sphere. The same is true for continuous
Cameron--Martin translations by local averaging and absolute
continuity. This last fact will be used before applying the sphere tilt.

\section{Perimeter Moments Under Interior Constraints}\label{mom}
Choose a nonnegative smooth test $\varphi$ of integral one supported
in a sufficiently small disk about the origin in $\D$. For each fixed
pair $p,q$ its support can be chosen so that both test images are
in disjoint neighborhoods of their centers avoiding every heavy mark
and the root, uniformly over the loops in \eqref{infinite}. In fact
apply a M\"obius map $T_i$ sending the center to zero, the opposite
center to infinity and the root to 1. Then
\[
  \rho_i=|(T_i f_i)'(0)|\le4
\]
by Koebe's theorem, and the growth theorem gives the assertion.
Write $B_i=\langle W_i,\varphi\rangle$ and
$H_K=\{\max_i|B_i|\le K\}$. Define the event
\begin{equation}\label{E}
 E_{p,q,K}=\{p\in\Omega_+,\,q\in\Omega_-,\ \max_i|B_i|_{\tau=0}\le K\}
 \quad\text{under }\Paux .
\end{equation}
All constants in the estimates may depend on $p,q,\varphi,K$ and
on a fixed moment parameter, but are uniform for sufficiently small
$\kap$. We write $C$ for such constants.

\begin{lemma}[A Rooted Circle Moment]\label{circle}
For $s<4/\kap-1$ one has
\begin{equation}\label{gamma}
 \E L_i^s=\frac{\E M^{s+1}}{\E M},\qquad
 \E M^w=(2\pi)^w
 \frac{\Gamma(1-\kap w/4)}{\Gamma(1-\kap/4)^w},\quad w<4/\kap ,
\end{equation}
where $M=N_{\gamma,i}(\T)$. In particular
$\E L_i^{\zeta/\kap+O(1)}\le e^{C/\kap}$ for each fixed real $\zeta<4$.
\end{lemma}
\begin{proof}
The second identity is R\'emy's formula \cite[Theorem 1.1]{remy}
for the kernel $-2\log|x-y|$ on the circle. For bounded continuous
$h$, integrating $h(M)$ against one length mark at $x$ shifts the
chaos at $y$ by $\exp\{(\kap/4)N(x,y)\}=|x-y|^{-\kap/2}$.
To justify this, first use smooth averages and Gaussian translation.
Off a fixed arc about $x$ pass to the limit by $L^2$ convergence.
On that arc the expected shifted mass is bounded by a constant
times the integral of $|x-y|^{-\kap/2}$, uniformly in the cutoff,
by the kernel bound in Section~\ref{reg}. This tends to zero with
the arc length. Uniform integrability of the unshifted mass gives
$\E[Mh(M)]=2\pi\E h(L_i)$ by rotation. Equality of the laws allows
all nonnegative tests. For the stated asymptotic bound the gamma
argument stays in a compact subset of $(0,\infty)$.
\end{proof}

\begin{lemma}[Control of the Scalar]\label{scalar}
The unspecified constant of \eqref{pairlaw} satisfies
$C_\kap(p,q)\le e^{C/\kap}$.
\end{lemma}
\begin{proof}
Conditionally on the loop, write
$(B_1+B_2)/2=\tau+m+\gamma Z$ with $Z$ centered Gaussian.
Uniformly in the loop, if $L=\log\rho_1+\log\rho_2$, then
\begin{equation}\label{radii}
 m=(1-\kap/4)L+O(1),\qquad \operatorname{Var} Z=-L/4+O(1).
\end{equation}
Indeed on each test support $|f_i'|_g\asymp\rho_i$ and
$d(f_i(z),f_i(w))\asymp\rho_i|z-w|$ by distortion and the growth
bound after moving $w$ to the center. The central pole contributes
$-\kap\log\rho_i+O(1)$ to $B_i$. The derivative contributes
$(2+\kap/2)\log\rho_i+O(1)$. Each variance before averaging the
two fields is $-\log\rho_i+O(1)$ and the cross covariance is bounded.
Integrability of the remaining logarithms gives \eqref{radii}.

On $H_K$, $\tau\ge-K-m-\gamma Z$. Integrating from this lower limit
to infinity and then taking the Gaussian expectation bounds the
conditional mass by
\[
 \frac{\kap}{b_\kap}
 \exp\!\left\{\frac{b_\kap(K+m)+b_\kap^2\operatorname{Var}Z/2}{\kap}\right\}
 \le e^{C/\kap}.
\]
The coefficient of $L$ in the numerator is
$b_\kap(1-\kap/4-b_\kap/8)>0$ and $L\le2\log4$.
In \eqref{pairlaw} with the scalar removed, take $0\le u\le1$,
$\pi\le L_i\le4\pi$ and $|\gamma Y_i(\varphi)|\le1$.
The probability of these field constraints tends to one by
\eqref{gamma} at $s=1,2$ and Gaussian scaling. For a fixed large
$K$ they imply $H_K$, and the mass without the scalar is at least
$e^{-C/\kap}$. Comparison gives the lemma.
\end{proof}

\begin{proposition}[Two-Disk Moment Estimate]\label{moment}
For $0\le \zeta<8$,
\begin{equation}\label{high}
 \int_{H_K}\ell^{\zeta/\kap}\dd\mathcal H_\kap\le e^{C/\kap},\qquad
 \E_0[\one_{E_{p,q,K}}\lambda_\gamma^0(\Sph)^{\zeta/\kap}]
       \le e^{C/\kap}.
\end{equation}
In addition, the mass on $H_K$ of any event $D$ concerning the
two pinned disk fields in \eqref{pairlaw} is at most
$e^{C/\kap}\Pi(D)^{1/2}$.
\end{proposition}
\begin{proof}
Put $G_i=\gamma Y_i(\varphi)$. On $H_K$,
$t_i=-G_i+O_K(1)$ and the allowed $u$ interval has length at most
$2K$. Use $u=(t_1+t_2)/2+\log L_1+\log L_2$. The integrand after
integrating in $u$, including the moment, is bounded relative to
$\Pi$ by
\begin{equation}\label{product}
 e^{C/\kap}
 \prod_{i=1}^2 L_i^{\zeta/(2\kap)-1/2}
 \exp\!\left\{\frac{(a_\kap-\zeta/4+\kap/4)G_i}{\kap}\right\}.
\end{equation}
Choose a H\"older exponent $h>1$ with $h\zeta/2<4$ for the powers of
$L_i$. Apply Lemma~\ref{circle} and the Gaussian exponential formula
with the conjugate exponent. For $\zeta=0$ the same argument bounds
the $L^2(\Pi)$ norm of \eqref{product} by $e^{C/\kap}$, giving
the assertion about events. There is no independence assumption
between $L_i$ and $G_i$.

For the second bound integrate $0\le\tau\le1$ in
\eqref{infinite}. On $E_{p,q,K}$ this implies $H_{K+1}$,
and \eqref{remove} gives
$\lambda_\gamma^0(\Sph)\le e^{C\kap}\ell$ for the auxiliary
length at $\tau$. The integral of $e^{-b_\kap\tau/\kap}$ on this
interval is bounded below by $e^{-C/\kap}$.
Use the first part and the anchor ratio in \eqref{ratios}.
\end{proof}

\section{Identifying the Unweighted Boundary Measures}\label{base}
The interior distribution of a field does not continuously determine
its boundary chaos. We give the compactness statement needed to pass
from one to the other. In the auxiliary argument only, use a countable
set of smooth compactly supported interior tests separating distributions,
dense on compact subsets in the test-function topology, and give their
values the product topology. Include $\varphi$. For measures use a
countable dense set of tests in the unit ball of $C(\T)$ including
the constant one. Use summable weights on the truncated coordinate
distances throughout.

\begin{lemma}[Pinned Disk Fields]\label{pinned}
Let $\mathcal K_M$ consist of pairs
\[
       (w,e^{\Tr w/2}\dd s),\qquad w\in H^1(\D),\quad
       \int_\T\Tr w\dd s=0,\quad
       D_\D(w):=\frac1{4\pi}\int_\D|\nabla w|^2\le M .
\]
This set is compact. For each open neighborhood $O$ of $\mathcal K_M$,
\begin{equation}\label{goodshape}
 \limsup_{\kap\downarrow0}\kap\log
 \Pi\{(\gamma Y_i+D_\kap,N_i^*)\notin O\}\le -M .
\end{equation}
\end{lemma}
\begin{proof}
The pinned Dirichlet balls are bounded in $H^1$ by Poincar\'e.
On such balls traces are compact in $L^2$ and exponentials of their
absolute values are bounded in every finite $L^p$. Indeed for
$k\ge 2$ the $L^k$ norm of a trace is bounded by $C\sqrt{k}$ times
its $H^{1/2}$ norm. For $k>2$ this follows by Hausdorff--Young and
H\"older on the Fourier coefficients with the weight $(1+|n|)^{1/2}$,
using $\sum_n(1+|n|)^{-k/(k-2)}=O(k)$. Expand the exponential in a
series. Weak $H^1$ convergence therefore gives convergence of the
trace densities in $L^1$. This proves compactness.

Let $J_h w(x)$ average $w$ with smooth probability kernel of radius
$h$ centered at $(1-2h)x$, for $x\in\ol\D$. Uniformly on $H^1$ balls,
$\|J_h w-w\|_{L^2}\le Ch\|w\|_{H^1}$ and
$\|J_h w\|_{H^1}\le C\|w\|_{H^1}$ by integration on line segments
and a change of variables. Interpolation into $H^{3/4}$ and the
trace theorem give uniform convergence in boundary $L^2$. Thus
$e^{J_hw/2}\dd s$ converges to the stated graph uniformly on
the pinned ball. At fixed $h$ the map from the weak $H^1$ ball to
$C(\T)$ given by $J_h$ is continuous.

We give the stochastic approximation since the weight at the
root changes with $\kap$. Let $K_{h,k}(x,y)$ be the mixed covariance
of two averages of $Y_i$. It satisfies
\begin{equation}\label{mixed}
 -2\log 2\le K_{h,k}(x,y)\le C+2\log^+(1/|x-y|)
\end{equation}
and tends off the diagonal to $N(x,y)$. The bound also applies to
semicircle averages in smooth boundary charts of bounded distortion.
Indeed $|1-z\bar w|\ge|z-w|$. At separation above a large multiple
of the larger radius use distance comparison. Otherwise the larger
kernel at scale $r$ puts mass at most $Ca$ in a ball of radius
$ar$ for $0<a<1$. Integrate this estimate in $-\log a$.
For fixed small $\alpha>0$, write
\[
 Z_{\alpha,h}(b)=\int_\T b(x)
 \exp\{\alpha J_hY_i(x)/2-\alpha^2K_{h,h}(x,x)/8\}\dd s(x).
\]
Take $b=\omega_\kap=\psi|1-x|^{-\kap/2}$ for a continuous test $\psi$
on the circle. The mixed second moment uses
$\exp\{\alpha^2 K_{h,k}/4\}$. For small $\kap_0,\alpha$ it is
dominated after multiplication by $|\omega_\kap(x)\omega_\kap(y)|$ by
\[
 C_\psi |1-x|^{-\kap_0/2}|1-y|^{-\kap_0/2}|x-y|^{-\alpha^2/2},
\]
which is integrable by H\"older. Thus the $L^2$ distance from the
limit $Z_{\alpha,0}(\omega_\kap)$ tends to zero uniformly in
$0<\kap\le\kap_0$ by the mixed moment formula.

The Gaussian Mehler operator with parameter $\gamma/\alpha$ takes
$Z_{\alpha,h}$ to $Z_{\gamma,h}$, also at $h=0$. Nelson's inequality
\cite[\S1]{nelson} bounds the $L^{1+\alpha^2/\kap}$ norm of the
difference at coupling $\gamma$ by the $L^2$ norm just estimated.
This is the small-noise chaos argument used for quantum disks
in \cite[\S3]{unit}. Markov's inequality gives, for each $e>0$,
\begin{equation}\label{approx}
 \lim_{h\downarrow0}\limsup_{\kap\downarrow0}\kap\log
 \Pi\{|Z_{\gamma,h}(\omega_\kap)-N_i^*(\psi)|>e\}=-\infty .
\end{equation}

For completeness, at fixed $h$ the Gaussian vector consisting of
$Y_i$ on finitely many interior tests and $J_hY_i|_\T$ takes values
in $\R^m\times C(\T)$. Its small-noise LDP is the Gaussian LDP
\cite[Theorem 1.1]{baldi}, with cost the infimum of $D_\D(w)$ over
pinned functions giving that vector. This follows from the GFF
Cameron--Martin norm $\int|\nabla w|^2/(2\pi)$ and linearity of
the tests. At fixed $h$ the Wick correction tends uniformly to one,
the weight tends to one in $L^1$, and $D_\kap$ vanishes on the
tests. The corresponding maps converge uniformly on bounded sets of
the vector space. To pass to $O$, choose a positive distance from
$\mathcal K_M$ to the closed set $O^c$ and discard the tail of the
coordinate metric below a quarter of this distance. For small $h$
the smoothed image of the energy ball is within another quarter.
An open neighborhood of the compact Gaussian vector sublevel still
satisfies these constraints with a positive margin for small $\kap$.
The cost outside that neighborhood is at least $M$. Apply
\eqref{approx} to the finitely many remaining tests. This proves
\eqref{goodshape}.
\end{proof}

\begin{lemma}[Local Identification]\label{local}
For $I(z)<\infty$ define the two candidate measures
\[
       \lambda_i^0(z)=(F_i)_*(e^{\Tr u_i/2}\dd s).
\]
They agree. Denote their value by $\lambda^0(z)$. For any
neighborhood $V$ of this measure and any $H<\infty$ there exists
a neighborhood $O$ of $z$ such that
\begin{equation}\label{identify}
 \limsup_{\kap\downarrow0}\kap\log
 \Prob\{Z_\gamma\in O,\,\lambda_\gamma^0\notin V\}\le-H .
\end{equation}
\end{lemma}
\begin{proof}
The functions $u_i$ belong to $H^1(\D)$. For $v\circ F_i$ use
conformal invariance of Dirichlet energy and Poincar\'e with the
mean fixed on an interior disk, by exhaustion. For the logarithmic
derivative use the finite-energy characterization in
\cite[Theorem 8.1]{wang}, putting a point of the opposite open side
at infinity. The round metric adds a smooth bounded function of
the bounded image coordinate with finite pulled-back energy.
The same applies in any of the $f_i$ charts.

Choose $p,q$ strictly inside the respective sides of $z$, away from
all marks. They stay there on a neighborhood of $z$. The disk
automorphisms $\psi_i=F_i^{-1}f_i$ converge smoothly on $\ol\D$
as the geometry tends to this point, by the interior normalizations
and $\psi_i(1)=1$. At $\tau=0$ the auxiliary fields can be recovered
on interior tests from the base coordinates as
\begin{equation}\label{rechart}
 W_i^0=(U_{\gamma,i}-t-S\circ F_i)\circ\psi_i+
          \gamma Q\log|\psi_i'|+A_\kap\circ f_i .
\end{equation}
Along every sequence of realizations with $Z_\gamma\to z$ and
$\kap\to0$, these fields converge on the tests to
$\widetilde u_i=u_i\circ\psi_i+2\log|\psi_i'|$ in the limiting charts.
Indeed tests transported by $\psi_i$ converge in $H^1$. On compact
interior sets each logarithmic pole is locally uniformly integrable
under the maps, by local univalence and convergence of the derivatives.
In particular one can take a fixed $K$ in \eqref{E} throughout a
neighborhood for all sufficiently small $\kap$.

Here are the probabilistic details of the compactness argument.
For any prescribed $H$, there is a compact set $\mathcal C_H$ of
pairs of disk data, each entry of the form
\[
           (w+c,e^{(\Tr w+c)/2}\dd s),\qquad
                 D_\D(w)\le M,\quad |c|\le J ,
\]
where $w$ is pinned, such that, on $E_{p,q,K}$, lying outside
\emph{any fixed open neighborhood} of $\mathcal C_H$ costs at
least $H$ under $\Prob$. Here the data are $W_i^0$ and the two
auxiliary lengths at $\tau=0$. To see this first work on $H_{K+1}$
under \eqref{infinite}. By Proposition~\ref{moment} and
Lemma~\ref{pinned}, either pinned pair outside a neighborhood of
$\mathcal K_M$ has upper log mass at speed $1/\kap$ at most $C-M/2$.
The same estimate with a bound tending to $-\infty$ holds for
large $|t_i|$, since $|t_i|\le |G_i|+K+C$ there. The constants in
the event comparison are independent of $M,J$. Integrate
$0\le\tau\le1$ as in \eqref{high}, subtract $\tau$ from the fields
and multiply lengths by $e^{-\tau/2}$. These operations on compact
intervals are continuous and only enlarge the allowed constants by
one. Compactness gives a neighborhood of the pinned pairs sufficient
for any prescribed output neighborhood. Finally apply both estimates
in \eqref{ratios} and choose $M,J$ large enough. This proves the
assertion. The bounds concern events measurable in $(X,\eta)$,
before imposing $Z_\gamma\in O$.

Consider sequences approaching $z$ for which these auxiliary disk
data have distance tending to zero from $\mathcal C_H$. Every
subsequence has a further limit in this compact set. The interior
tests and \eqref{rechart} force its first coordinates to be
$\widetilde u_i$. Equality of $H^1$ functions as distributions
forces equality of their traces. Hence the two disk measure limits
are determined. Their pushforwards by $f_i$ converge to
$\lambda_i^0(z)$ by the ordinary boundary Jacobian. The correction
$e^{-A_\kap/2}$ is uniformly bounded and tends to one uniformly
outside any neighborhood of $\{0,p,q\}$. Since the limiting measures
have no atoms, the correction preserves the weak limits, by first
removing small closed balls. Both corrected pushforwards at finite
$\kap$ equal $\lambda_\gamma^0$.

Such sequences exist when $H>I(z)$ by the LDP lower bound for
shrinking open neighborhoods, applied one neighborhood at a time
and subtracting the bad event. This proves equality of the candidates.
For any open $V$ containing their common value, the sequential
argument gives a fixed neighborhood of $z$, a fixed neighborhood of
$\mathcal C_H$ and a positive cutoff for $\kap$ on which the good
data force membership in $V$. Otherwise one could take all three
sizes tending to zero and contradict the preceding limit. This
gives \eqref{identify}.
\end{proof}

\begin{proposition}[Unweighted Extension]\label{unweighted}
$(Z_\gamma,\lambda_\gamma^0)$ has good rate $I$ on the graph
of $\lambda^0$ and infinite rate elsewhere.
\end{proposition}
\begin{proof}
For an open set about a graph point take a product neighborhood
and use \eqref{identify} with $H>I(z)$, subtracting the error from
the base lower bound. This proves the joint lower bound.
The map $\lambda^0$ is continuous on every sublevel $\{I\le L\}$.
Indeed take $H>L$ in \eqref{identify} and let $V$ be an open ball
about $\lambda^0(z)$. Any other point of this sublevel in $O$ must
map into $\ol V$, by the just proved joint lower bound applied to
$O\times(\ol V)^c$. This proves compactness of graph sublevels.
If a closed set misses the graph up to height $L$, choose product
neighborhoods disjoint from it at all graph points of that sublevel.
Shrink the base neighborhoods using \eqref{identify} with $H>L$.
Finitely many cover the base sublevel. The base upper bound outside
their union and the finitely many error bounds inside give an upper
exponent at most $-L$. Increase $L$ to the required infimum.
\end{proof}

\section{A Gaussian Projection at Each Heavy Mark}\label{pole}
Write $B_r(x)$ for an open round ball. Fix an event $E=E_{p,q,K}$
and any prescribed mark $x=p_j$, possibly zero.
The two test images avoid a fixed ball about $x$. This choice allows
a projection which leaves $E$ unchanged (Figure~\ref{projectfig}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[shift={(0,0)}]
\fill[sea!6] (-2.36,1.22) -- (-2.36,-.45)
 to[out=32,in=165] (0,0) to[out=-15,in=205] (2.36,.48)
 -- (2.36,1.22) --cycle;
\draw[ink,very thick] (-2.36,-.45)
 to[out=32,in=165] (0,0) to[out=-15,in=205] (2.36,.48);
\draw[brick,densely dashed] (0,0) circle (.84);
\fill[brick!18] (0,0) circle (.32);
\draw[brick] (0,0) circle (.32);
\fill[brick] (0,0) circle (1.7pt);
\node[brick] at (0,.54) {$x$};
\foreach \xx/\yy/\name in {-1.57/.63/p,1.57/-.7/q}{
\filldraw[fill=sea!16,draw=sea] (\xx,\yy) ellipse (.29 and .17);
\fill[sea] (\xx,\yy) circle (1.2pt);
\node[sea,right] at (\xx+.27,\yy) {$\name$};}
\node[ink] at (-1.89,-.7) {$\Omega_-$};
\node[ink] at (1.86,.9) {$\Omega_+$};
\node[brick] at (0,-1.13) {Projection near the mark};
\end{scope}
\begin{scope}[shift={(4.04,-.7)}]
\draw[-{Latex[length=1.7mm]},steel] (-.12,0)--(4.02,0);
\draw[-{Latex[length=1.7mm]},steel] (0,-.08)--(0,1.96);
\draw[brick,very thick] (0,1.42)--(.72,1.42)--(2.72,0)--(2.9,0)
 to[out=0,in=180] (3.25,-.21) to[out=0,in=180] (3.6,0)--(3.79,0);
\draw[densely dotted,steel] (.72,0)--(.72,1.42);
\node[left] at (0,1.42) {$1$};
\node[left] at (0,.1) {$0$};
\node[below] at (.72,0) {$r'$};
\node[below] at (2.72,0) {$R$};
\node[above,ink] at (2.36,1.51) {$h_r$ in log radius};
\node[above,steel,font=\scriptsize,align=center] at (3.3,.23) {mean\\correction};
\draw[steel,->] (3.32,.21)--(3.27,-.12);
\end{scope}
\end{tikzpicture}
\caption{Schematic near a mark on the seam. The two test images
(shaded ellipses) are outside the support of the translation.
The compensating bump has disjoint support from the taper.
The same projection works when the mark misses the seam.}
\label{projectfig}
\end{figure}

\begin{lemma}[Local Length Decay]\label{decay}
For $0<s<\zeta<8$ and all sufficiently small $\kap$, uniformly in
$0<r<r_0$,
\begin{equation}\label{decayest}
 \big\|\one_E\lambda_\gamma^0(B_r(x))\big\|_{L^{s/\kap}(\Paux)}
 \le C r^{(\zeta-s)/8}.
\end{equation}
The radius $r_0$ and the constant may depend on $E,x,\zeta,s$.
\end{lemma}
\begin{proof}
Take a deterministic continuous mean-zero Cameron--Martin function
$h_r$ equal to one on $B_r(x)$ and supported away from the two test
images. It can be chosen with
\begin{equation}\label{cap}
 \|h_r\|_{\rm CM}^2=\frac1{2\pi}\int|\nabla_g h_r|^2\dd A_g,
 \qquad V_r:=\|h_r\|_{\rm CM}^{-2}=\log(1/r)+O(1).
\end{equation}
In a stereographic coordinate centered at $x$, let $r'$ be the
coordinate radius, comparable to $r$. Taper from 1 to 0 by
$\log(R/|z|)/\log(R/r')$ on $r'<|z|<R$, with $R$ fixed and
small. The Dirichlet norm squared is $1/\log(R/r')$ by conformal
invariance. The mean is $O(1/\log(R/r'))$. Remove it by a fixed
smooth bump of integral one in a disjoint outer annulus, with
the appropriate coefficient. The added energy is
$O(\log^{-2}(R/r'))$. All supports lie inside the avoided ball.

Under $\Paux$ split the Gaussian along this direction,
\[
        \gamma X=X^\perp+T h_r,\qquad
        T\sim\mathcal N(0,\kap V_r),
\]
where $T$ is independent of $(X^\perp,\eta)$. The event $E$ is
measurable in the latter variables by the support restriction.
By \eqref{remove} and translation covariance,
\begin{equation}\label{decompose}
 \lambda_\gamma^0(B_r(x))=e^{T/2}W,\qquad
                       W=W(X^\perp,\eta)\ge0 .
\end{equation}
One does not need a chaos defined conditionally at $T=0$. Indeed
the left side multiplied by $e^{-T/2}$ is invariant almost surely
under each fixed translation of $T$. Integrate over the translation
against a positive density and use Fubini. For almost every
$(X^\perp,\eta)$ the function agrees at Lebesgue almost every
pair of scalar arguments, proving the representation.

Using the higher moment of the total length in \eqref{high} gives
\[
 \E_0[\one_E W^{\zeta/\kap}]
 \le \exp\{(C-\zeta^2 V_r/8)/\kap\}.
\]
Take the $L^{\zeta/\kap}$ norm, decrease the exponent to $s/\kap$ on
the probability space and restore the independent factor in
\eqref{decompose}. Its $L^{s/\kap}$ norm is $e^{s V_r/8}$.
Thus the resulting bound is $\exp\{C/\zeta-(\zeta-s)V_r/8\}$, which
is \eqref{decayest}.
\end{proof}

\begin{proposition}[Removal of All Cutoffs]\label{cutoff}
Choose $0<s<\zeta<8$ with $\zeta-s>4\max_j\chi_j$. Put
$\beta_j=(\zeta-s)/8-\chi_j/2>0$. For each $E$ as above,
\begin{equation}\label{weighted}
 \left\|\one_E\int_{B_r(p_j)}e^{S/2}\dd\lambda_\gamma^0
 \right\|_{L^{s/\kap}(\Paux)}\le C r^{\beta_j}.
\end{equation}
Under \eqref{law}, for each $e>0$ and $\mathcal B_r=\bigcup_j B_r(p_j)$,
\begin{equation}\label{super}
 \lim_{r\downarrow0}\limsup_{\kap\downarrow0}\kap\log
 \Prob\left\{e^{t/2}\int_{\mathcal B_r}e^{S/2}\dd\lambda_\gamma^0>e\right\}
 =-\infty .
\end{equation}
\end{proposition}
\begin{proof}
For $r$ small the other poles are bounded near each $p_j$.
On the annulus of radii $2^{-k-1}r,2^{-k}r$ bound $e^{S/2}$ by
$C(2^{-k}r)^{-\chi_j/2}$. There is no atom at the center.
Minkowski's inequality with $s/\kap\ge1$ and \eqref{decayest}
give a geometric series with ratio $2^{-\beta_j}$.
This proves \eqref{weighted}. The choice of $s,\zeta$ is possible
precisely because $\max_j\chi_j<2$. For almost sure finiteness at
fixed small $\kap$, the countable family of auxiliary pairs and
integer $K$ covers almost every sample. The smallness restrictions
in the moment and annulus arguments depend on $s,\zeta$ and the charges,
not on $K$ or the pair. In particular for fixed $\kap$ the comparison
constants and the anchor masses need only be finite.

For \eqref{super} fix $H>0$. Cover the compact sublevel $\{I\le H\}$
by finitely many base neighborhoods as in \eqref{rechart}, each
implying its own $E$ for small $\kap$, and on their union bound
$|t|\le J_H$ by continuity of the round mean. The base upper bound
gives exponent at most $-H$ off this union. Inside, discard the
neighborhood constraint after replacing the threshold by
$e e^{-J_H/2}$. The remaining event with $E$ depends only on
$(X,\eta)$. By \eqref{ratios}, Markov's inequality and
\eqref{weighted} its upper exponent is at most
\[
        C_H+\frac{s}{2}\log\!\left(
                  \frac{C_H r^{\min_j\beta_j}}{e e^{-J_H/2}}\right).
\]
First let $r\downarrow0$ and then $H\uparrow\infty$. No uniform
comparison over all Jordan domains is required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For small $\gamma$, \eqref{weighted} proves that
\begin{equation}\label{fulllength}
       \lambda_\gamma=e^{(S+t)/2}\lambda_\gamma^0,\qquad
       \nu_{\gamma,i}=(F_i^{-1})_*\lambda_\gamma
\end{equation}
are finite. They have the asserted support and diffuseness by
\eqref{remove}. Off the poles this is exactly the continuous-shift
rule for intrinsic length. The whole-circle check follows separately
in Section~\ref{reg}.

We first prove a deterministic consequence of \eqref{super}.
For fixed $r$ the extended integral
\[
       (t,\xi)\longmapsto e^{t/2}\int_{\mathcal B_r} e^{S/2}\dd\xi
\]
is lower semicontinuous by the open balls and the value $+\infty$
at the poles. If it exceeded $e>0$ at a graph point of
Proposition~\ref{unweighted} with $I\le H$, the open-set lower
bound there would give exponent at least $-H$. For all sufficiently
small $r$ this contradicts \eqref{super}. Consequently
\begin{equation}\label{uniform}
 \lim_{r\downarrow0}\sup_{I(z)\le H}
       e^{t/2}\int_{\mathcal B_r}e^{S/2}\dd\lambda^0(z)=0 .
\end{equation}
In particular the target integrals are finite even for labels
at contact. The limit measures on $\T$ have exactly
the densities \eqref{target}.

Replace $e^{S/2}$ by a bounded continuous truncation
$\min(e^{S/2},m)$ on the sphere. At fixed $m$ pushforward by this
weight and multiplication by $e^{t/2}$ are continuous on the
unweighted state space. In total variation the errors are bounded
by the integrals in \eqref{super} and \eqref{uniform} for any fixed
$r$ once $m$ is large enough. Hence the approximate maps converge
uniformly on each rate sublevel and the random outputs are
exponentially good approximations. Explicitly, for an open
neighborhood of a finite graph point choose $m$ with its approximate
image inside a smaller ball and error exponent below the negative
cost. Subtract the error probability in the lower bound. For a
closed set missing the graph through height $H$, its distance
from that compact graph is positive. Choose the uniform error below
one third this distance and the random error exponent below $-H$.
The closed-set upper bound for the truncated map gives exponent
at most $-H$. Uniform convergence on sublevels gives goodness.

Finally the inverse boundary pushes are continuous on the relation
$\operatorname{supp}\xi\subset F_i(\T)$. Indeed for convergent
$F_{i,n},\xi_n$ on that relation any weak subsequential limit of
the pullbacks pushes to $\xi$, and injectivity determines it.
Their masses are bounded and $\T$ is compact. The relation is closed
under this convergence. Total mass is continuous, and every
finite-rate mass is strictly positive by \eqref{target}.
For the logarithm use continuity at those points, or close inverse
images and observe that no point of zero mass has finite rate.
\end{proof}

\section{Regularization on the Whole Circle}\label{reg}
We verify the convention in Theorem~\ref{main} directly at fixed,
sufficiently small $\gamma$. This section uses only the auxiliary
pair law, the disk kernel calculation and the independence in the
reference law. It neither assumes the joint LDP nor uses
\eqref{super}. There are two issues. The automorphism changing
$f_i$ to $F_i$ depends on the sample. Also a test on the entire
circle sees the insertion at the root.

\subsection{A Uniform Estimate for Random Changes of Chart}
For $w$ near the real axis in the upper half-plane let
$\Phi_\psi(w)=\psi(e^{iw})$, where $\psi$ is a disk automorphism
fixing 1. For fixed $h$ take $w=\theta+h e^{i\alpha}$, $0<\alpha<\pi$,
and write $J_{h,\psi}$ for the average with respect to
$\dd\alpha/\pi$ after composition with $\Phi_\psi$. The notation here
refers to semicircles. On each compact family of automorphisms all
derivatives used below are uniformly bounded, and the first derivative
is bounded away from zero in a collar. Write $x=e^{i\theta}$ and let
\[
 X_{h,\psi}=J_{h,\psi}Y_i,\qquad
 \Xi_{h,\psi}(\dd\theta)=
 \exp\{\gamma X_{h,\psi}(\theta)/2-
           \kap\operatorname{Var}(X_{h,\psi}(\theta))/8\}\dd\theta .
\]

\begin{lemma}[Uniform Semicircle Averages]\label{semicircle}
Fix $0<\epsilon<1/20$. For all sufficiently small $\kap$, on each
compact family of the above automorphisms,
$\Xi_{h,\psi}$ converges weakly in probability, uniformly in $\psi$,
to
\[
       \Xi_{0,\psi}=|\psi'(x)|^{-1}(\psi^{-1})_*N_{\gamma,i}.
\]
Moreover the least $C$ such that
$\Xi_{h,\psi}(J)\le C|J|^{1-\epsilon}$ for all circular intervals
$J$ and all $\psi$ is bounded in probability as $h\downarrow0$.
The same bound holds almost surely with a finite random constant at
$h=0$.
\end{lemma}
\begin{proof}
We give the estimates so that the uniformity over the possibly
field-dependent normalization is explicit. For deterministic $\psi$
the mixed estimate \eqref{mixed} proves the $L^2$ assertion for
bounded tests, identifying the limit by mixed moments with the
pushforward of the original Wick chaos. The factor $|\psi'|^{-1}$
changes the reference arclength. At a fixed coupling $\alpha_0=1/2$
the $L^2$ error on any test of supremum norm at most one is
$O(h^{1/8})$ uniformly. Indeed in the mixed second moment expansion
the region $|x-y|\le\sqrt h$ contributes at most
$C h^{(1-\alpha_0^2/2)/2}$ to the squared error. On its complement
each logarithm differs from its limiting value by $O(\sqrt h)$,
and the common power bound is integrable. Mehler contraction gives
\begin{equation}\label{netLp}
 \big\|\Xi_{h,\psi}(b)-\Xi_{0,\psi}(b)\big\|_{1+\alpha_0^2/\kap}
        \le C h^{1/8}\qquad (|b|\le1)
\end{equation}
for each deterministic test and parameter. The limit here uses the
same Gaussian field.

For the limiting mass of an interval $J$ of length at most one,
order $m$ Gaussian integration gives
\[
  \E N_{\gamma,i}(J)^m\le C_m
       |J|^{m-\kap m(m-1)/4}.
\]
For integer $m$ first use \eqref{mixed} on regularizations, then
rescale the interval and use Fatou. The product of
$|x_j-x_k|^{-\kap/2}$ over pairs is integrable, for example by
H\"older when $\kap\binom m2/2<1$. Choose $m\epsilon>3$ and
then $\kap$ small enough. Summing Markov bounds on dyadic intervals
and covering arbitrary arcs by a bounded number of comparable dyadic
ones proves the almost sure assertion. It transfers to the entire
compact family by the formula for $\Xi_{0,\psi}$.

We detail the interpolation from nets. Parameterize $\psi$ by
$\psi(0)$ in a closed disk of radius less than one, and include
$\theta$ for a total of three real parameters. For distance $a\le h$
between two parameters at this fixed $h$,
\begin{equation}\label{incr}
   \E|X_{h,\psi}(\theta)-X_{h,\psi'}(\theta')|^2
            \le C (a/h)^{1/2}.
\end{equation}
To see this, move one of the two arcs in a covariance by at most
$Ca$. For either logarithm, where the original or new distance
is below $2Ca$, the integral of the absolute logarithmic difference
is $O(a/h)$ by the ball mass bound in \eqref{mixed}, after dividing
both distances by $a$. For the reflected term use
$|1-z\bar w|\ge|z-w|$ for the small-distance bound. Elsewhere
integrate $Ca$ divided by the distance in dyadic annuli up to $h$
and bound the rest by $Ca/h$. This gives
$C(a/h)(1+\log(h/a))$, which proves \eqref{incr} after expanding
the variance. These same estimates give continuous versions at fixed
$h$ by the Gaussian moment bound. They also justify evaluating the
distribution on a random arc. Approximate its image by moving each
point slightly inward and smoothing there with an interior kernel
of comparable radius. The uniform ball estimate persists by averaging
the resulting translated and contracted arcs. Thus the approximations
converge at each parameter in $L^2$ and obey \eqref{incr} uniformly.
The net argument below, at fixed $h$ and with starting mesh tending
to zero, gives uniform convergence in probability. This realizes
the averages as limits of interior tests even at a random parameter.

Use a mesh of size $h^4$ and dyadic refinements of sizes
$a_j=2^{-j}h^4$. The probability that some neighboring or parent
increment exceeds $(a_j/h)^{1/8}$ is bounded, after summation, by
\[
       \sum_{j\ge0} C a_j^{-3}
          \exp\{-c(h/a_j)^{1/4}\}=o(1).
\]
Thus replacing the parameter by its initial net point changes the
Gaussian by $o(1)$ uniformly in probability. For the variance,
direct scaling and reflection of the semicircle give
\begin{equation}\label{var}
 \operatorname{Var}X_{h,\psi}(\theta)=
           2\log(1/h)-2\log|\psi'(x)|+o(1)
\end{equation}
uniformly. In detail, the direct logarithm uses
$|\Phi_\psi(w)-\Phi_\psi(w')|$, and reflection uses
$|1-\Phi_\psi(w)\ol{\Phi_\psi(w')}|
 =|\Phi_\psi(w')|\,|\Phi_\psi(w)-\Phi_\psi(\bar w')|$.
After factoring out $h|\psi'(x)|$ in both differences, the errors
in their logarithms are $O(h)$ by smoothness and nonvanishing
derivative. The two unit semicircle logarithms average to zero
together. Hence the Wick densities change by a factor $1+o(1)$
in probability between a point and its net point.

The $\psi$ net has $O(h^{-8})$ elements. Include all dyadic intervals
of length at least $h^{1/16}$ and any fixed finite list of continuous
tests of norm at most one. Their number is $O(h^{-1})$.
By \eqref{netLp} and the union bound the errors there are at most
$h^{1/16}$ with probability tending to one, provided
$(1+\alpha_0^2/\kap)/16>10$. For continuous tests the limiting
expressions vary uniformly continuously in $\psi$ almost surely.
This proves uniform weak convergence, using also the total mass test.
For intervals at these scales the error is no larger than their
length. For smaller intervals, $\sup_{\psi,\theta}
\dd\Xi_{h,\psi}/\dd\theta\le h^{-\epsilon/16}$ with probability
tending to one when $\kap$ is small enough. Indeed at the $O(h^{-12})$
net points apply the Gaussian tail bound with variance
$\le 3\log(1/h)$ to $(\gamma/2)X_{h,\psi}$ at threshold
$(\epsilon/32)\log(1/h)$ and then use the increment estimate.
The smallness condition on $\kap$ is independent of the compact
family since the leading variance coefficient is universal.
Now $|J|h^{-\epsilon/16}\le |J|^{1-\epsilon}$ when
$|J|\le h^{1/16}$. Covering arbitrary arcs finishes the proof.
\end{proof}

By \eqref{var}, multiplying the Wick density by the correction for
$h^{\kap/4}$ and the term $\gamma Q\log|\Phi_\psi'|$ gives the
limiting factor $|\psi'(x)|$. It cancels the inverse derivative
in Lemma~\ref{semicircle}. This proves the covariance used in
\eqref{remove} off the root. The extra density from $D_\kap$ is
bounded by $C(|1-x|+h)^{-\kap/2}$. This follows from the same
logarithmic arc bound near 1 and ordinary distance comparison away
from it. For $\kap/2<\epsilon$, multiplying by this density changes
the interval exponent $1-\epsilon$ to at worst $1-2\epsilon$,
by summing over dyadic distances to 1 for arcs near 1.
These statements hold under the finite probabilities in use.
Indeed the marginal law of the pinned fields under any finite
restriction of \eqref{pairlaw} is absolutely continuous relative to
$\Pi$. One can first restrict $0\le\tau\le1$ and then subtract $\tau$.
Even if a restriction is expressed on the sphere, a $\Pi$-null
event has zero pullback by Proposition~\ref{pair}. Absolute continuity
of finite measures transfers convergence in probability and bounds
in probability. Exhaust the automorphisms by compact families, and
then the countable chart events. The pinned fields can be read
measurably from the disk fields by removing $D_\kap$ and their
remaining boundary means, using the limit of circular averages.

\subsection{Small Balls in the Physical Sphere}
\begin{lemma}[Distortion for Small Coupling]\label{distort}
For each $\epsilon>0$ and all sufficiently small $\kap$, almost
surely there are finite positive random constants such that, for
$i=+,-$ and $y=1-|z|$,
\begin{equation}\label{der}
          c y^\epsilon\le |F_i'(z)|_g\le C y^{-\epsilon}
                   \quad (z\in\D).
\end{equation}
\end{lemma}
\begin{proof}
It suffices to prove this for $f_i$, since a fixed disk
automorphism on each sample changes the constants only.
Work in the coupling of Proposition~\ref{pair} restricted to
$0\le\tau\le1$. In a bounded plane chart with an opposite
interior point at infinity the round and plane metrics are
comparable on the image closure, with sample-dependent constants.
Use a Whitney net with $O(2^n)$ centers in
$2^{-n-1}\le 1-|z|\le2^{-n}$, of mesh $2^{-n}/16$.
At each center average the field identity
\begin{equation}\label{identity}
 \gamma Q\log|f_i'|_g=\gamma Y_i-\gamma X\circ f_i
                +D_\kap-A_\kap\circ f_i+t_i-\tau
\end{equation}
against a smooth probability density of fixed shape and radius
$2^{-n}/16$. On the averaging ball, for large $n$,
$|D_\kap|+|A_\kap\circ f_i|\le C(\eta,\kap)+C_1\kap n$,
where $C_1$ is deterministic. Indeed the interior centers eventually
stay a positive distance from the image collar. The distance to
the root is bounded below by $c(\eta)2^{-2n}$ by growth and
distortion. The logarithmic derivative differs on this ball from
its center value by $O_\eta(1)$.

The $Y_i$ average has variance at most $C_2 n+O(1)$ under $\Pi$.
Before applying the disk comparison, condition on the loop in
\eqref{infinite}. The $X\circ f_i$ average is centered Gaussian
with variance at most $C_2 n+O_\eta(1)$ by
$d(f_i(z),f_i(w))\ge c(\eta)(1-|z|)^2|z-w|$, a consequence of
Koebe's lower growth estimate after moving $z$ to the center.
The constant $C_2$ can be universal. Thus for any fixed $\xi>0$,
when $\kap$ is sufficiently small, both absolute averages after
multiplication by $\gamma$ are at most $\xi n$ eventually at all net
points. Indeed the union bound is summable, bounded for large $n$
by $C2^n\exp(-\xi^2 n/(4C_2\kap))$. Apply Borel--Cantelli separately
under the two marginal laws and use the preceding absolute continuity
argument for the pinned field. Independence between these two
averages is unnecessary. Since $\gamma Q\ge2$, first choosing
$\xi$ and then $\kap$ so that $(2\xi+C_1\kap)/2<\epsilon\log 2$
gives \eqref{der} at the net points. Bounded distortion extends it
to all points with an enlarged random constant. Transfer by the
chart cover and \eqref{ratios}.
\end{proof}

\begin{lemma}[A Cover of the Angular Preimage]\label{packing}
Suppose $F$ satisfies \eqref{der} and maps onto one side with zero
on its boundary. For any $1/2<\rho\le1$ and small $r$, the set
$\{\theta:d(F(\rho e^{i\theta}),0)<r\}$ can be covered by at most
$C b^{-4\epsilon}$ intervals of length $C b$, where
$b=r^{1/(1-\epsilon)}$. The constants are uniform in $\rho$.
\end{lemma}
\begin{proof}
Use a bounded plane chart as above. Write $y=1-\rho$ and
$Y=\max(y,b)$. Move the points radially to depth $Y$ if needed.
Their images remain within $Cr$ of the root, by integrating the
upper bound in \eqref{der}. If the set is nonempty then $Y$ is
small for small $r$, by compactness of the interior. Choose a
maximal set of angles separated by $4b$. At the moved points
the interior disks of radius $b/8$ are disjoint. By Koebe each
image contains a disk centered at the corresponding image point
of radius at least $c b Y^\epsilon\ge c b^{1+\epsilon}$. Their
centers are within $Cr$ of zero. Area comparison bounds their
number by $C(1+r/b^{1+\epsilon})^2\le C'b^{-4\epsilon}$.
Maximality gives the claimed cover.
\end{proof}

\begin{proposition}[Whole-Circle Cutoff]\label{whole}
In the chart $w\mapsto e^{iw}$, average
$U_{\gamma,i}(e^{iw})+\gamma Q\log|ie^{iw}|$ at
$w=\theta+h e^{i\alpha}$ with $\dd\alpha/\pi$. Its exponential
with coefficient $1/2$, times $h^{\kap/4}\dd\theta$, converges in
probability weakly on the whole circle to $\nu_{\gamma,i}$.
\end{proposition}
\begin{proof}
Use $F_i=f_i\circ\psi$ and \eqref{light}. In addition to the
auxiliary disk field and a scalar, one averages $(S-A_\kap)\circ F_i$
in the logarithmic chart. All nonroot terms are bounded on a
sufficiently thin collar for a fixed sample. Let $\chi_0$ denote
the charge at zero, or zero if absent. The root term of $-A_\kap$
is bounded above. Jensen's inequality therefore bounds the new
factor by a finite random constant times
\[
 \frac1\pi\int_0^\pi
    d\big(F_i(e^{i(\theta+h e^{i\alpha})}),0\big)^{-\chi_0/2}
       \dd\alpha .
\]
For fixed $\alpha$ the circle has radius $e^{-h\sin\alpha}$
and the angular shift $h\cos\alpha$ is independent of $\theta$.
By Lemmas~\ref{semicircle} and \ref{packing}, including the
$D_\kap$ weight, the unshifted auxiliary length in the preimage
of $B_r(0)$ at this radius and shift is at most
\[
     C_h b^{1-2\epsilon-4\epsilon}
        = C_h r^{(1-6\epsilon)/(1-\epsilon)},
\]
where $C_h$ is bounded in probability uniformly as $h\downarrow0$.
This bound holds simultaneously in $\alpha$ and all sufficiently
small $r$, with a sample-dependent upper cutoff for $r$.
Choose $\epsilon$ so that $(1-6\epsilon)/(1-\epsilon)>\chi_0/2$,
then choose $\kap$ as required in the lemmas. Summation over
dyadic annuli gives a positive power of $r$ also with the
singular weight. On $|\theta|\le a$, $h\le a$, all the images in
the integral are within $C a^{1-\epsilon}$ of zero. This follows
from \eqref{der} by radial segments to depth comparable to $a$
and an angular segment there. Localize the finite random constants
and the positive collar radii first. The regularized mass of this
arc tends to zero in probability in the iterated limit $h\downarrow0$,
$a\downarrow0$. Off it convergence follows by
Lemma~\ref{semicircle}, \eqref{var} and continuity of the remaining
shifts. Since the limit has no atom at 1 this proves the assertion.
\end{proof}

\section{Consequences and Tests of the Exponents}\label{apps}

\begin{cor}[Boundary Clocks and Perimeter Cost]\label{clocks}
Let $C_{\gamma,i}(s)$ be the $\nu_{\gamma,i}$ mass of the
counterclockwise arc from $1$ to $e^{2\pi i s}$ divided by
$\ell_\gamma$, with endpoint values $0,1$. Theorem~\ref{main}
holds jointly with $C_{\gamma,i}$, their inverses and
$C_{\gamma,-}^{-1}(1-C_{\gamma,+}(\cdot))$ in uniform topology.
At finite rate use the same formulas with \eqref{target}.
For $\ell>0$ the marginal perimeter cost is
\begin{equation}\label{marginal}
 \inf_{\eta,\s,v}\left\{\IL(\eta)+D(v)
 -2\delta\log\frac{\ell}{L(\eta,v)}
 +\Lambda R(v)\frac{\ell^2}{L(\eta,v)^2}\right\}-m_* ,
\end{equation}
where $L(\eta,v)$ is the length in \eqref{target} at $t=0$
and the infimum uses the allowed labels and finite-energy data.
\end{cor}
\begin{proof}
The absence of atoms gives pointwise and then uniform convergence
of the monotone clocks under weak convergence at every such limit.
Full support makes them strictly increasing. Compactness gives
uniform convergence of the inverses and then of the composition.
These are continuous mappings at the finite-rate points on the
almost sure state space. The reversal of orientation on the second
circle explains $1-C_{\gamma,+}$. For \eqref{marginal} solve
$\ell=e^{t/2}L(\eta,v)$ for $t$ and insert it in \eqref{rate}.
\end{proof}

\begin{cor}[A Perimeter Penalty]\label{penalty}
Under the normalized tilt $\exp(-\tau_0\ell_\gamma/\kap)$,
$\tau_0\ge0$, the rate on the same graph becomes
$I+\tau_0\ell-\min(I+\tau_0\ell)$. For fixed geometry and $v$
the optimizing $s=e^{t/2}$ is
\[
   s=\frac{2\delta}{
    \sqrt{(\tau_0 L(\eta,v)/2)^2+4\Lambda R(v)\delta}
                          +\tau_0 L(\eta,v)/2}.
\]
\end{cor}
\begin{proof}
The tilt exponent is continuous and bounded above. For the lower
bound use a neighborhood on which the exponent changes by at most
a prescribed error. For the upper bound partition $[0,T]$ into
short closed intervals of length at most that error in perimeter,
and use the closed-set bound on each. The tail has exponent at
most $-\tau_0 T$ when $\tau_0>0$. Apply both bounds also to the
normalization. Differentiating in $t$ gives
$\Lambda R(v)s^2+\tau_0 L(\eta,v)s/2=\delta$, with the unique
positive solution displayed above. At $\tau_0=0$ it gives
$e^t=\delta/(\Lambda R(v))$.
\end{proof}

\begin{cor}[Uniform Power on Rate Sublevels]\label{power}
For each $H<\infty$, each $j$ and each $0<\beta<1-\chi_j/2$,
\[
 \sup_{I(z)\le H}\lambda(z)(B_r(p_j))\le C_{H,j,\beta}r^\beta
 \quad\text{for all sufficiently small }r.
\]
\end{cor}
\begin{proof}
Choose $\zeta,s$ as in Proposition~\ref{cutoff} with $\beta_j>\beta$.
Repeat the proof of \eqref{super} for this ball alone with a
cover of $\{I\le H+1\}$ and threshold $r^\beta$.
The term in the logarithm now contains $r^{\beta_j-\beta}$.
Hence for each sufficiently small fixed $r$ the upper exponent
is at most $-H-1$. Since $\xi\mapsto\xi(B_r(p_j))$ is lower
semicontinuous, Theorem~\ref{main} rules out a value greater than
$r^\beta$ at cost at most $H$.
\end{proof}

\subsection{What Can Fail Near a Pole}
A sequence of diffuse measures on a straight arc can converge
weakly while its singular integrals diverge. For $0<\chi<2$ add
to arclength a uniform mass $r^{\chi/4}$ on $[r,2r]$. This
perturbation vanishes in total variation but its integral against
$x^{-\chi/2}$ is at least $2^{-\chi/2}r^{-\chi/4}$. This example
explains the need for \eqref{super}, even given a good LDP
for the unweighted measures.

On a smooth circle through one charge, with $v$ smooth, the singular
part of \eqref{target} has mass comparable to $r^{1-\chi/2}$
in a ball of radius $r$ when $\chi<2$. At $\chi=2$ the integral
already diverges logarithmically. Thus the strict threshold cannot
be removed in a theorem including all such contacts. For example
if $\max_j\chi_j=1.9$, one may take $\zeta=7.9$ and $s=0.1$ in
\eqref{weighted}. This gives $\min_j\beta_j=0.025$.
Using only the single circle moment range $\zeta<4$ in the same
projection would reach only $\chi<1$. We make no assertion about
an optimal distributional moment at $\zeta=8$.

Even for $\chi<2$, the endpoint power in Corollary~\ref{power}
can fail at a single finite-rate point. Use the extended real line
through the root, anchors $i,-i$, and a charge $\chi$ at zero.
Choose the remaining marks off this line to satisfy \eqref{orders}.
Near zero let $v(z)=2\log\log(1/|z|)$, smoothly cut off outside a
small disk and then centered. The local Dirichlet integral is a
constant times $\int_0^{r_0}\dd r/(r\log^2(1/r))<\infty$, and
$R(v)<\infty$. Along the line the length in $B_r(0)$ is comparable
to $r^{1-\chi/2}\log(1/r)$, by integration of the density in
\eqref{target}. Thus the loss of an arbitrarily small power is
necessary in this class.

\Needspace{12\baselineskip}
\subsection{Scope of the Extension}
The disk boundary and loop laws matter. Hughes \cite{hughes}
studies welding with two normalized circle measures. Fan and Tu
\cite{ft} study a weight-two disk with its area and length and
an annular restriction of a loop measure. In \eqref{law} the two
disk fields are sampled through one ambient sphere. The comparison
\eqref{pairlaw} is used only with auxiliary light marks. It does
not factor the final heavy fields into independent disks. The
argument keeps the contact states of \cite{fixed}, whose Theorem 1
also gives an obstruction to discarding those states in the loop
upper bound. Formula \eqref{marginal} is an LDP for a random length.
Conditioning at an exact length would require an additional
disintegration estimate.

The following table summarizes which measure is in force during
each step. The event $E$ always refers to \eqref{E}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}l X X@{}}
\toprule
Measure & Variables or weight & Use in the proof\\
\midrule
$\Prob$ & Fixed charges and independent rooted loop &
Joint LDP and final pole cutoff\\
$\Paux$ & Mean-zero sphere GFF and rooted loop &
Projection on $E$ before the sphere tilt\\
$\mathcal H_\kap$ & Two light bulk marks, root insertion and free mode &
Infinite measure with the exact two-disk image\\
$\Pi$ & Independent pinned disk GFFs &
Moment and trace estimates before applying \eqref{pairlaw}\\
\bottomrule
\end{tabularx}
\end{center}

\Needspace{23\baselineskip}
\begingroup
\raggedright

\endgroup

\begin{thebibliography}{99}
\label{refs}
\setlength{\itemsep}{4pt}\setlength{\parsep}{0pt}
\bibitem{ahs} M. Ang, N. Holden and X. Sun.
\emph{The SLE loop via conformal welding of quantum disks}.
\href{https://doi.org/10.1214/23-EJP914}{Electron. J. Probab. 28 (2023), article 30}.
\arx{2205.05074v2}.
\bibitem{ars} M. Ang, G. R\'emy and X. Sun.
\emph{FZZ formula of boundary Liouville CFT via conformal welding}.
\arx{2104.09478v3}.
\bibitem{nelson} D. Bakry, F. Bolley and I. Gentil.
\emph{Dimension dependent hypercontractivity for Gaussian kernels}.
\arx{1003.5072v1}.
\bibitem{baldi} P. Baldi.
\emph{Tightness and exponential tightness of Gaussian probabilities}.
\arx{2001.02516v1}.
\bibitem{unit} Y. Fan and Z. Tu.
\emph{The semiclassical limit of unit-area quantum disks}.
\arx{2610.02436v1}.
\bibitem{ft} Y. Fan and Z. Tu.
\emph{Large Deviations for Quantum Disks and the SLE Loop Measure}.
\href{https://hexagonmath.org/2612.06959v3}{Hexagon 2612.06959v3},
\href{https://aixiv.online/abs/2612.09859}{aiXiv 2612.09859}.
\bibitem{hughes} L. Hughes.
\emph{Large deviations for $\mathrm{SLE}_{\kappa}$ loops via conformal
welding of quantum discs}. \arx{2612.37260v1}.
\bibitem{remy} G. R\'emy.
\emph{The Fyodorov--Bouchaud formula and Liouville conformal field theory}.
\arx{1710.06897v3}.
\bibitem{wang} Y. Wang. \emph{Equivalent descriptions of the Loewner energy}.
\arx{1802.01999v3}.
\bibitem{fixed} D. Wu. \emph{Rooted SLE Loops and Quantum Spheres
with Fixed Heavy Marks}. \href{https://hexagonmath.org/2612.12233v1}{Hexagon 2612.12233v1} (2026),
Theorems 1--2 and Sections 4--6.
\bibitem{zhan} D. Zhan. \emph{SLE loop measures}.
Probab. Theory Related Fields 179 (2021), 345--406.
Numbering from \arx{1702.08026v4}.
\end{thebibliography}
\end{document}